\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The sharp asymptotic for distinct multiples in an interval: a Lean formalization},pdfauthor={Will Howe; Grant Huffman; Jensen Kohlmeyer; Liam Kruer},pdfsubject={Erdos problem 710; a complete formalization in Lean 4}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cstar}{c_*}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\title[Formalizing Erd\H{o}s problem 710]{The sharp asymptotic for distinct multiples in an interval: a Lean formalization}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 2, 2026}
\thanks{Email addresses: \href{mailto:howew@purdue.edu}{\nolinkurl{howew@purdue.edu}} (Will Howe),
\href{mailto:huffma97@purdue.edu}{\nolinkurl{huffma97@purdue.edu}} (Grant Huffman),
\href{mailto:jenwin@purdue.edu}{\nolinkurl{jenwin@purdue.edu}} (Jensen Kohlmeyer),
\href{mailto:kruerl@purdue.edu}{\nolinkurl{kruerl@purdue.edu}} (Liam Kruer).}

\begin{document}
\begin{abstract}
Let $f(n)$ be the least nonnegative integer $h$ for which the open interval
$(n,n+h)$ contains distinct integers $a_1,\ldots,a_n$ satisfying $i\mid a_i$.
We give a complete Lean~4 formalization of the asymptotic formula
\[
 f(n)\sim\frac{\sqrt2}{e}\,n\sqrt{\log n}.
\]
This formula was previously announced by Turturean. The lower bound uses
completely multiplicative weights, an exact convolution over powers of $2$
and $3$, and two inverse-exponential profiles. For the upper bound, we construct
fractional matching weights from finite histograms of prime valuations.
Explicit oscillation and stability estimates transfer the continuous transport
identities to the integer divisibility graph, including the smallest sources.
The companion development proves both bounds for all sufficiently large
integers and checks their correspondence with the original open-interval
minimum. Its complete theorem has been replayed, together with its imported
declarations, by Lean's kernel from an empty environment.
\end{abstract}
\maketitle

\section{Introduction}

Choosing a multiple of each positive integer just beyond $n$ is individually
easy. Requiring all of the chosen multiples to be distinct produces a global
matching problem. Erd\H{o}s and Pomerance studied this phenomenon in
\cite{EP}; the diagonal asymptotic is recorded as Erd\H{o}s problem~710
\cite{E92,Bloom}.

For $n\in\N$, define $f(n)$ to be the least $h\in\N$ such that there is an
injection $a:\{1,\ldots,n\}\to\N$ with
\begin{equation}\label{eq:original}
 n<a(i)<n+h,\qquad i\mid a(i)\quad(1\le i\le n).
\end{equation}
The minimum exists: $a(i)=(n+1)i$ is admissible when $h=n^2+1$.
We take $f(0)=0$, which agrees with the empty matching convention.

\begin{theorem}\label{thm:main}
For the minimum in \eqref{eq:original},
\begin{equation}\label{eq:main}
 \lim_{n\to\infty}\frac{f(n)}{n\sqrt{\log n}}
 =\cstar,\qquad \cstar:=\frac{\sqrt2}{e}.
\end{equation}
The limit is along all natural numbers.
\end{theorem}

The formula in Theorem~\ref{thm:main} was announced earlier by David
Turturean \cite{Turturean}. We do not claim priority for its mathematical
discovery. The present contribution is a complete formalization and a
finite-histogram implementation of the upper-bound transport. In particular,
the proof does not posit an unproved approximation principle for atomic
prime-factor distributions. The lower bound follows the elementary
two-prime convolution method described in the earlier manuscript.

Throughout the proof we put
\begin{equation}\label{eq:scale}
 L=\log n,\qquad S=n\sqrt L.
\end{equation}
All assertions involving these quantities are made for sufficiently large
$n$, so that $L>0$. The argument proves a leading asymptotic and does not
assert an effective threshold or a second-order term.

\subsection*{AI assistance}
OpenAI Codex assisted with mathematical proof development, Lean code, and
the preparation of this manuscript. The verification claims below refer to
the recorded compiler and kernel checks. They are not a claim of independent
human refereeing or of acceptance by a journal or prize committee.

\section{The finite matching reductions}

Let $M(n)$ be the least right endpoint $T$ for which distinct multiples of
$1,\ldots,n$ can be selected from $(n,T]\cap\N$. The two conventions satisfy
the exact identity
\begin{equation}\label{eq:endpoint}
 f(n)=M(n)-n+1\qquad(n\ge1).
\end{equation}
Indeed, the integers in $(n,T]$ are precisely those in
$(n,n+(T-n+1))$. Consequently, a matching with right endpoint
$T=\lfloor cS\rfloor$ gives $\limsup f(n)/S\le c$.

We use two familiar consequences of finite matching theory. They are
included to specify the precise inequalities transferred to Lean.

\begin{lemma}[Weighted obstruction]\label{lem:obstruction}
Suppose $U_i\ge0$ and $V_m\ge0$ are weights on $1\le i\le n$ and
$n<m\le T$, respectively. If $U_i\le V_m$ whenever $i\mid m$, then a
matching into $(n,T]$ implies
\[
 \sum_{i=1}^n U_i\le\sum_{n<m\le T}V_m.
\]
\end{lemma}
\begin{proof}
Sum $U_i\le V_{a(i)}$ along the matching and use injectivity and
nonnegativity of the target weights.
\end{proof}

\begin{lemma}[Fractional matching]\label{lem:fractional}
Let $w(i,m)\ge0$ vanish unless $i\mid m$ and $n<m\le T$. If
\begin{equation}\label{eq:rows-columns}
 \sum_m w(i,m)\ge1\quad(1\le i\le n),\qquad
 \sum_{i=1}^n w(i,m)\le1\quad(n<m\le T),
\end{equation}
then there is a matching into $(n,T]$.
\end{lemma}
\begin{proof}
For a set $A$ of sources, summing the row inequalities over $A$ and then
the column inequalities over its set $N(A)$ of neighbors gives
$|A|\le |N(A)|$. Hall's theorem \cite{Hall} gives the matching.
\end{proof}

\section{Multiplicative weights and scalar profiles}

For $y>0$ and a prime $p>3$, put
\begin{equation}\label{eq:bp}
 b_y(p)=\max\left\{0,\frac{1-\sqrt{p/y}}{1+\sqrt{p/y}}\right\}.
\end{equation}
Assign weight $1$ to the primes $2$ and $3$, and extend completely
multiplicatively to positive integers:
\[
 \rho_y(m)=\prod_{\substack{p^a\parallel m\\p>3}} b_y(p)^a.
\]
In particular, prime powers retain their full multiplicities.

\begin{lemma}\label{lem:cofactor}
For every positive integer $q<y$,
\begin{equation}\label{eq:cofactor}
 \rho_y(q)\ge\frac{1-\sqrt{q/y}}{1+\sqrt{q/y}}.
\end{equation}
\end{lemma}
\begin{proof}
Write $h(t)=(1-t)/(1+t)$. For $a,b\ge0$, clearing positive
denominators gives
\[
 h(a+b)\le h(a)h(b),
\]
since the difference of the cross-products is $2ab(a+b)\ge0$.
Let $p_1,\ldots,p_r$ list, with multiplicity, the prime factors of $q$
that exceed $3$. Each $\sqrt{p_j}\ge2$, and $x+y\le xy$ for
$x,y\ge2$. Induction, including the empty-list case, therefore gives
\[
 \sum_{j=1}^r\sqrt{p_j}\le\prod_{j=1}^r\sqrt{p_j}\le\sqrt q.
\]
Put $t_j=\sqrt{p_j/y}$. Then $\sum_jt_j\le\sqrt{q/y}<1$.
The function $h$ is decreasing and nonnegative on $[0,1]$.
Induction using the displayed two-variable inequality yields
\[
 h\!\left(\sqrt{q/y}\right)
 \le h\!\left(\sum_jt_j\right)
 \le\prod_jh(t_j)=\rho_y(q).
\]
For $r=0$, the last product is $1$, and the conclusion still holds.
\end{proof}

For $t\in[0,1]$, let $u(t),v(t)\in[0,1]$ be the unique solutions of
\begin{equation}\label{eq:inverse-profiles}
 u e^{u-1}=t,\qquad v e^{1-v}=t,
\end{equation}
and set $\Phi(t)=1-u(t)$ and $H(t)=1+v(t)$. The defining maps are continuous
and strictly increasing on $[0,1]$.

\begin{lemma}\label{lem:envelope}
For $r,t\in[0,1]$,
\begin{equation}\label{eq:envelope}
 \Phi(t)\le H(r)\frac{1-\sqrt{rt}}{1+\sqrt{rt}}.
\end{equation}
\end{lemma}
\begin{proof}
Write $x=u(t)$ and $z=v(r)$. The exponential inequality
$(1-d)e^d\le1$, with $d=(x-z)/2$, gives
$(2+z-x)e^{(x-z)/2}\le2$. Multiplication by $\sqrt{xz}$ and the
arithmetic-geometric mean inequality give
\[
 (2+z-x)\sqrt{xz}\,e^{(x-z)/2}\le x+z.
\]
Since $\sqrt{rt}=\sqrt{xz}\,e^{(x-z)/2}$, rearrangement is exactly
\eqref{eq:envelope}.
\end{proof}

For a fixed endpoint $T$, define
\begin{equation}\label{eq:lower-weights}
 U_i=\rho_y(i)\Phi\!\left(\frac{T}{yi}\right)\ind_{i>T/y},
 \qquad V_m=\rho_y(m)H(m/T)\quad(m\le T).
\end{equation}
If $i\mid m\le T$ and $i>T/y$, write $m=iq$. Then $q<y$ and
$(m/T)(T/(yi))=q/y$. Lemmas~\ref{lem:cofactor} and \ref{lem:envelope},
together with multiplicativity, imply $U_i\le V_m$. For $i\le T/y$ the
inequality follows from $U_i=0$. Thus \eqref{eq:lower-weights} supplies a
weighted obstruction on every divisibility edge, not merely on average.

\section{Counting powers of two and three}

Put $A=\log2$, $D=\log3$, and
\[
 \Psi(t)=\#\{(a,b)\in\N^2:Aa+Db\le t\},
\]
with $\Psi(t)=0$ when $t<0$.

\begin{lemma}\label{lem:lattice}
As $t\to\infty$,
\begin{equation}\label{eq:lattice}
 \Psi(t)=\frac{t^2}{2AD}+\frac{A+D}{2AD}t+o(t).
\end{equation}
Consequently, for every fixed $0<c_1<c_2$ and $C>0$,
\begin{equation}\label{eq:lattice-increment}
 \Psi(t+s)-\Psi(t)=\frac{ts}{AD}
 +\frac{s^2+(A+D)s}{2AD}+o(L)
\end{equation}
uniformly for $c_1L\le t\le c_2L$ and $|s|\le C\log L$.
\end{lemma}
\begin{proof}
Let $N=\lfloor t/A\rfloor$. Exact summation gives
\[
 \Psi(t)=(N+1)\left(\frac tD+1\right)
 -\frac{A}{2D}N(N+1)
 -\sum_{a=0}^{N}\left\{\frac tD-a\frac AD\right\}.
\]
The number $A/D$ is irrational, since a rational relation would give an
equality between nontrivial powers of $2$ and $3$. For an irrational
rotation, the average of the fractional-part function tends uniformly in
the initial phase to $1/2$. One proves this first for Fourier characters by
the finite geometric-series formula, then for continuous periodic
functions by uniform approximation, and finally for fractional parts by
continuous upper and lower approximations near the jump. Hence the last
sum is $(N+1)/2+o(N)$ uniformly in the phase. Expanding $N=t/A+O(1)$
proves \eqref{eq:lattice}.

The remainder divided by $t$ is uniformly small once $t$ exceeds a fixed
threshold. Both $t$ and $t+s$ lie in a fixed positive multiple of $L$ for
large $L$. Subtracting the two expansions therefore gives
\eqref{eq:lattice-increment}, uniformly on the stated range.
\end{proof}

We also use the elementary bound
\begin{equation}\label{eq:lattice-global}
 0\le\Psi(t)\le(1+t/A)(1+t/D)\qquad(t\ge0).
\end{equation}

\section{An exact probabilistic convolution}

Every positive integer has a unique representation $2^a3^b r$ with
$(r,6)=1$. Consequently, for $X>0$,
\begin{equation}\label{eq:arithmetic-convolution}
 F_y(X):=\sum_{m\le X}\rho_y(m)
 =\sum_{\substack{r\le X\\(r,6)=1}}\rho_y(r)\Psi(\log(X/r)).
\end{equation}
This is an exact counting identity.

For each prime $3<p\le y$, let $E_p$ be an independent geometric random
variable with
\[
 \Prob(E_p=k)=(1-b_y(p))b_y(p)^k\quad(k\ge0),
\]
and put
\begin{equation}\label{eq:random-log}
 U=\sum_{3<p\le y}E_p\log p,\qquad
 Z_y=\prod_{3<p\le y}(1-b_y(p))^{-1}.
\end{equation}
The random integer $R=\prod p^{E_p}$ has probability
$\rho_y(r)/Z_y$ at every supported integer $r$. Unique factorization
therefore turns \eqref{eq:arithmetic-convolution} into
\begin{equation}\label{eq:prob-convolution}
 F_y(e^t)=Z_y\E\Psi(t-U).
\end{equation}

\begin{lemma}\label{lem:mean-tail}
We have $\E U\sim y/2$ as $y\to\infty$. If $y=\beta L$, where
$\beta>0$, and $\theta>\beta/2$, then there is $c>0$ such that
\begin{equation}\label{eq:tail}
 \Prob(U>\theta L)\le e^{-c\sqrt L}
\end{equation}
for all sufficiently large $L$.
\end{lemma}
\begin{proof}
For $p\le y$,
\[
 \frac{b_y(p)}{1-b_y(p)}=\frac{\sqrt{y/p}-1}{2}.
\]
The prime number theorem, with partial summation, gives
\[
 \sum_{p\le y}\frac{\log p}{\sqrt p}\sim2\sqrt y,
 \qquad \sum_{p\le y}\log p\sim y.
\]
Removing $2$ and $3$ changes the resulting expression by $O(\sqrt y)$,
so
\[
 \E U=\frac{\sqrt y}{2}\sum_{3<p\le y}\frac{\log p}{\sqrt p}
 -\frac12\sum_{3<p\le y}\log p\sim\frac y2.
\]

For the tail, choose a small $0<\delta<1/2$ and let
$\lambda=\delta/(2\sqrt y)$. The elementary inequality
$\log p\le2\sqrt p$ implies
$\lambda\log p\le\delta(1-b_y(p))$. Using
$e^t-1\le(1+\delta)t$ for $0\le t\le\delta$, the geometric generating
function and $-\log(1-x)\le x/(1-x)$ give
\begin{equation}\label{eq:mgf}
 \log\E e^{\lambda U}\le K_\delta\lambda\E U,
 \qquad K_\delta=\frac{1+\delta}{1-\delta(1+\delta)}.
\end{equation}
Here $\delta$ is chosen so the denominator is positive, and
$K_\delta\to1$ as $\delta\downarrow0$. Choose it so that
$K_\delta\beta/2<\theta$. Markov's inequality then bounds the probability
in \eqref{eq:tail} by
$\exp(-\lambda(\theta L-K_\delta\E U))\le e^{-c\sqrt L}$.
\end{proof}

\begin{proposition}[Uniform weighted counting]\label{prop:weighted-count}
Fix $0<\beta<2$, $\beta/2<\theta<1$, and $C>0$. For $y=\beta L$, define
\begin{equation}\label{eq:main-weight}
 W=W_{\beta,\theta}(L)
 :=\frac{Z_y}{AD}\E\bigl[(L-U)\ind_{U\le\theta L}\bigr].
\end{equation}
Then $W>0$ for large $L$, $W\asymp Z_yL$, and
\begin{equation}\label{eq:uniform-count}
 F_y(e^{L+s})-F_y(e^L)=sW+o(W)
 \qquad(|s|\le C\log L)
\end{equation}
uniformly in $s$.
\end{proposition}
\begin{proof}
On $U\le\theta L$, the variable $t=L-U$ lies in
$[(1-\theta)L,L]$. Apply \eqref{eq:lattice-increment} inside
\eqref{eq:prob-convolution}. The linear term has expectation $sW/Z_y$;
the quadratic and remaining linear terms are $O((\log L)^2)=o(L)$.
The uniform remainder is $o(L)$. On the exceptional event, the two lattice
counts are at most $O(L^2)$ by \eqref{eq:lattice-global}, while
\eqref{eq:tail} makes their expected contribution $o(L)$.
Multiplication by $Z_y$ proves the asserted error.
Finally, $(1-\theta)L\le L-U\le L$ on the main event and that event has
probability tending to one. Thus $W$ is bounded above and below by positive
constant multiples of $Z_yL$.
\end{proof}

\section{The lower bound}

The two profile losses can be evaluated exactly:
\begin{equation}\label{eq:profile-losses}
 \int_0^\infty u(e^{-s})\dd s=\frac32,
 \qquad \int_0^\infty v(e^{-s})\dd s=\frac12.
\end{equation}
Indeed, \eqref{eq:inverse-profiles} gives
$s=-\log u+1-u$ on the left and $s=-\log v-1+v$ on the right, reducing
the integrals to $\int_0^1(1+u)\dd u$ and
$\int_0^1(1-v)\dd v$.

Fix $0<\kappa<\cstar$ and choose
\begin{equation}\label{eq:beta-choice}
 \kappa^2e^2<\beta<2,\qquad \beta/2<\theta<1.
\end{equation}
Let $T=\lfloor\kappa S\rfloor$, $y=\beta L$, and
\begin{equation}\label{eq:windows}
 a=\log(T/n),\qquad b=\log(ny/T).
\end{equation}
Both windows are positive and $O(\log L)$, and
\begin{equation}\label{eq:window-difference}
 b-a\longrightarrow\log(\beta/\kappa^2)>2.
\end{equation}

\begin{lemma}\label{lem:profile-comparison}
With the weights in \eqref{eq:lower-weights},
\begin{equation}\label{eq:weight-totals}
 \sum_{i\le n}U_i\ge W\left(b-\frac32-o(1)\right),
 \qquad
 \sum_{n<m\le T}V_m\le W\left(a+\frac12+o(1)\right).
\end{equation}
\end{lemma}
\begin{proof}
Place mass $\rho_y(m)$ at $\log(m/n)$. Proposition~\ref{prop:weighted-count}
says that the cumulative mass of this measure differs from that of
$W\dd s$ by $o(W)$, uniformly on $[-b,a]$. For a bounded monotone test
function, integration by layers bounds the integral discrepancy by the
cumulative discrepancy times a constant depending only on its height.
This statement applies to atomic measures as well as continuous measures.

For sources, the test function on $[-b,0]$ is
$\Phi(e^{-b-s})$, of height at most $1$; for targets it is
$H(e^{s-a})$, of height at most $2$. Their integrals against $\dd s$ are
\[
 b-\frac32+u(e^{-b})+\frac{u(e^{-b})^2}{2},
 \qquad
 a+\frac12-v(e^{-a})+\frac{v(e^{-a})^2}{2},
\]
respectively. The first is at least $b-3/2$, and the second at most
$a+1/2$. These inequalities prove \eqref{eq:weight-totals}.
\end{proof}

By \eqref{eq:window-difference}, the source total in
\eqref{eq:weight-totals} is eventually strictly greater than the target
total. Lemma~\ref{lem:obstruction} rules out a matching into $(n,T]$.
Using \eqref{eq:endpoint} and then letting $\kappa\uparrow\cstar$ gives
\begin{equation}\label{eq:liminf}
 \liminf_{n\to\infty}\frac{f(n)}S\ge\cstar.
\end{equation}

\section{A sharp variational inequality}

We turn to the upper bound. The analytic estimate that determines the
constant is elementary.

\begin{lemma}\label{lem:penalty}
For $m\ge0$ and $v>0$,
\begin{equation}\label{eq:penalty}
 \frac{m}{(1+2m)v}\le\frac m2+P(v),
 \qquad P(v):=\frac{\max(\sqrt2-\sqrt v,0)^2}{4v}.
\end{equation}
For $0<\ell\le2\le V$,
\begin{equation}\label{eq:penalty-integral}
 \int_\ell^V P(v)\dd v
 =\frac12\log(2/\ell)-\frac32+\sqrt{2\ell}-\frac\ell4.
\end{equation}
\end{lemma}
\begin{proof}
For $v\ge2$, the left side of \eqref{eq:penalty} is at most $m/2$.
For $v<2$, maximizing $m/((1+2m)v)-m/2$ over $m\ge0$ gives
$1+2m=\sqrt{2/v}$ and maximum $P(v)$; equivalently, clearing denominators
proves the inequality by a square. On $(0,2)$,
\[
 P(v)=\frac1{2v}-\frac{\sqrt2}{2\sqrt v}+\frac14.
\]
Integrating and using $P=0$ above $2$ gives \eqref{eq:penalty-integral}.
\end{proof}

Fix $c>\cstar$. Choose $b>0$ small, $B>1$, $0<\tau<1$, and $w>0$ so that
\begin{equation}\label{eq:strict-budget}
 \tau^{-1}\left(\frac B2+\frac12\log\frac2{b^2}
 -\frac32+\sqrt2b-\frac{b^2}4\right)
 <\log(c/b)-4w,
\end{equation}
and $b<\min(1,c/2)$. Such choices exist: at $B=\tau=1$ the expression
in parentheses is
$\log(\cstar/b)+\sqrt2b-b^2/4$, which is strictly less than
$\log(c/b)$ for small $b$. The strict inequality persists after a small
increase of $B$, a small decrease of $\tau$, and a sufficiently small
positive choice of $w$.

\section{Transport on a finite prime histogram}

Choose $s_0>0$ small enough that $V:=c/s_0>2$. Let
\begin{equation}\label{eq:grid}
 v_k=b^2+kh\quad(0\le k\le N),\qquad Nh=V-b^2.
\end{equation}
The mesh $h>0$ will be fixed sufficiently small before $n$ is allowed to
grow. Write $\nu_p(j)$ for the exponent of the prime $p$ in $j$.
For an integer $j\ge1$, define its logarithmic prime masses and
histogram densities by
\begin{equation}\label{eq:histogram}
 \mu_k(j)=\sum_{v_kL<p\le v_{k+1}L}\nu_p(j)\frac{\log p}{L},
 \qquad m_k(j)=\frac{\mu_k(j)}h.
\end{equation}
Unique factorization gives the exact budget
\begin{equation}\label{eq:mass-budget}
 \sum_{k=0}^{N-1}m_k(j)h\le\frac{\log j}{L}.
\end{equation}

For any nonnegative histogram $(m_k)$ of total mass at most $B$, put
\begin{equation}\label{eq:transport-coefficients}
 C_k=\frac{\tau}{m_k+\tau(1+m_k)},\quad
 D_k=C_k(1+m_k),\quad
 S_k=\sum_{r=k}^{N-1}D_r\log(v_{r+1}/v_r).
\end{equation}
Then $0<C_k,D_k\le1$, $S_N=0$, and
\begin{equation}\label{eq:column-coefficients}
 m_kC_k=\tau(1-D_k),\qquad
 1-D_k\le\tau^{-1}\frac{m_k}{1+2m_k}.
\end{equation}
The total deficit $\mathcal D$ satisfies
\begin{align}
 \mathcal D&:=\sum_k(1-D_k)\log(v_{k+1}/v_k)\notag\\
 &=\log(V/b^2)-S_0\notag\\
 &\le\tau^{-1}\left(\frac B2+\int_{b^2}^{V}P(v)\dd v\right)
 <\log(c/b)-4w.\label{eq:deficit}
\end{align}
The middle inequality follows by integrating \eqref{eq:penalty} on each
constant-density bin. In particular,
\begin{equation}\label{eq:tail-span}
 S_0>-\log s_0-\log b+4w.
\end{equation}

Let $K_w(t)=\max(w-|t|,0)/w^2$, so that $K_w\ge0$, its support is
$[-w,w]$, and its integral is $1$. Set $\sigma_0=\log s_0-2w$, and for
$v\in(v_k,v_{k+1}]$ define
\begin{equation}\label{eq:kernel}
 G_m(v,\sigma)=\frac{C_k}{v}
 K_w\left(\sigma-\sigma_0-S_k+D_k\log(v/v_k)\right).
\end{equation}
Values at bin endpoints are assigned consistently to the half-open bins.
When estimating a single bin, we use the continuous extension of its
displayed formula to that bin's two endpoints; changing endpoint values
does not change any of the integrals.

\begin{samepage}
\begin{proposition}\label{prop:transport}
The kernel \eqref{eq:kernel} has the following properties:
\begin{enumerate}
\item If $\log s_0\le\sigma\le-\log b+w$, then
\[
 \sum_k\int_{v_k}^{v_{k+1}}(1+m_k)G_m(v,\sigma)\dd v=1.
\]
\item For every $\vartheta\in\R$,
\[
 \sum_k\int_{v_k}^{v_{k+1}}m_kG_m(v,\vartheta-\log v)\dd v\le\tau.
\]
\item If $G_m(v,\sigma)\ne0$, then
\begin{equation}\label{eq:support}
 \log b+w<\sigma+\log v<\log c-w.
\end{equation}
\end{enumerate}
\end{proposition}
\end{samepage}
\begin{proof}
Set $x=\log v$. In the row integral the coefficient becomes
$C_k(1+m_k)=D_k$, while the kernel argument has slope $D_k$ in $x$.
The integral on a bin is therefore the integral of $K_w$ from
$\sigma-\sigma_0-S_k$ to $\sigma-\sigma_0-S_{k+1}$.
These intervals telescope. By \eqref{eq:tail-span}, their union covers
$[-w,w]$ on the indicated source range.

For a column, the argument has slope $D_k-1$. The identity
$m_kC_k=\tau(1-D_k)$ makes the bin integral $\tau$ times an integral of
$K_w$. The endpoint map
\[
 x\longmapsto x+S_k-D_k(x-\log v_k)
\]
has slope $1-D_k\ge0$ and joins continuously across the bins. The column
integrals consequently telescope to $\tau$ times the integral of $K_w$
on an interval, which is at most $\tau$. This also handles bins with
$m_k=0$, where the column contribution vanishes.

The same monotone endpoint map takes values between
$\log(b^2)+S_0$ and $\log V$. A nonzero kernel value differs from the
corresponding map value, after adding $\sigma_0$, by less than $w$.
Using \eqref{eq:tail-span} and $V=c/s_0$ proves \eqref{eq:support}.
\end{proof}

\section{Uniform discretization and one-prime stability}

Set $\ell=b^2$. On every bin, uniformly over all nonnegative histograms,
the kernel is bounded by $1/(\ell w)$. Both functions
$v\mapsto G_m(v,\sigma)$ and
$v\mapsto G_m(v,\vartheta-\log v)$ have oscillation at most
\begin{equation}\label{eq:oscillation}
 Kh,\qquad K=\frac1{\ell^2w^2}+\frac1{\ell^2w}.
\end{equation}
To see this, use the $1/w^2$ Lipschitz bound for $K_w$,
$|\log v-\log u|\le|v-u|/\ell$, and $0\le C_k,D_k\le1$.
For the column argument, $|D_k-1|\le1$ provides the same estimate.

\begin{lemma}[Finite quadrature]\label{lem:quadrature}
Let $g$ have oscillation at most $\eps$ about its left-endpoint value on
an interval of length $h$. Let nonnegative atomic weights in that interval
have total mass $M$. For $q\ge0$,
\begin{equation}\label{eq:quadrature}
 \left|\sum_r a_rg(x_r)-q\int g(v)\dd v\right|
 \le\eps(M+qh)+|M-qh|\,|g(v_{\rm left})|.
\end{equation}
\end{lemma}
\begin{proof}
Subtract $g(v_{\rm left})$ from both the finite sum and the integral.
Their two errors are bounded by $\eps M$ and $\eps qh$; the constant
terms differ by $(M-qh)g(v_{\rm left})$.
\end{proof}

Let
\[
 P_k(L)=\sum_{v_kL<p\le v_{k+1}L}\frac{\log p}{L}.
\]
The prime number theorem gives $P_k(L)\to h$ for every fixed bin.
Applying Lemma~\ref{lem:quadrature} to the row weights
$(1+\nu_p(j))\log p/L$ and density $1+m_k(j)$ yields a total row error
bounded by
\begin{equation}\label{eq:row-error}
 E_L=Kh\left(\sum_kP_k(L)+Nh+2B\right)
 +\frac1{\ell w}\sum_k|P_k(L)-h|.
\end{equation}
Thus $E_L\to2Kh(Nh+B)$. For columns with the fixed histogram of $j$,
the atomic mass is exactly $m_k(j)h$; the corresponding error is at most
$2KhB$.

The histogram used by an actual incoming edge is that of $j/p$, rather
than that of $j$. The following estimate controls this change.

\begin{lemma}\label{lem:stability}
For fixed $\ell,h,w,\tau,N$, there is a constant $C_0$ such that multiplying
an integer $j$ by one prime $p$ changes its kernel by at most
\begin{equation}\label{eq:stability}
 C_0\frac{\log p}{Lh}
\end{equation}
at every point of every bin, uniformly in the coordinate $\sigma$.
One admissible choice is
\[
 C_0=\frac{1+\tau}{\tau\ell w}
 +\frac{(2N+1)h}{\tau\ell^2w^2}.
\]
\end{lemma}
\begin{proof}
Multiplication by $p$ increases only its bin mass, by $\log p/L$ if it is
in the selected prime range. Hence every density changes by at most
$\delta=\log p/(Lh)$. Direct subtraction in
\eqref{eq:transport-coefficients} gives
\[
 |C(m)-C(m')|\le\frac{1+\tau}{\tau}|m-m'|,
 \qquad |D(m)-D(m')|\le\tau^{-1}|m-m'|.
\]
Each logarithmic bin length is at most $h/\ell$. Bounding the differences
of the two prefix sums that define $S_k$ gives
$|S_k-S'_k|\le2N\delta h/(\tau\ell)$. Apply the Lipschitz bound for $K_w$
and the bound $|\log(v/v_k)|\le h/\ell$ in \eqref{eq:kernel}. This gives
\eqref{eq:stability} with the displayed constant.
\end{proof}

Since $p\le VL$, the right side of \eqref{eq:stability} is bounded by
$C_0\log(VL)/(Lh)=o(1)$. Combining this with the column quadrature and
\eqref{eq:mass-budget}, the total regular column weight, before a final
amplification, is at most
\begin{equation}\label{eq:regular-column}
 \tau+\left(2Kh+C_0\frac{\log(VL)}{Lh}\right)B.
\end{equation}
In reindexing incoming edges, only primes that divide the target are
included. For a nondivisor, its valuation is zero; no artificial edge from
the integer quotient is added.

\section{Completion of the upper matching}

Choose an amplification factor $\gamma>1$ with $\gamma\tau<1$. Next
choose $s_0>0$ small enough, and then the fixed mesh $h$ small enough, that
\begin{equation}\label{eq:strict-margins}
 \gamma\bigl(1-2Kh(Nh+B)\bigr)>1,
 \qquad
 \gamma(\tau+2KhB)+\frac{2\gamma s_0}{c}<1.
\end{equation}
This is possible because $Nh=V-b^2$ remains fixed while $h\downarrow0$.
All parameters are now fixed independently of $n$.

Put
\begin{equation}\label{eq:integer-parameters}
 T=\lfloor cS\rfloor,\quad q=\lfloor b\sqrt L\rfloor,
 \quad I=\frac{s_0S}{L}.
\end{equation}
For large $n$, $q\ge1$, $VL\le T$, $2nq<T$, and
$\log T/L\le B$.

Sources $i>n/q$ are assigned the distinct targets $qi$, which lie in
$(n,nq]$. It remains to match $i\le n/q$ into $(nq,T]$.

For the regular sources $I<i\le n/q$, use edges $i\mapsto ip$ with weight
\begin{equation}\label{eq:regular-edge}
 \gamma\frac{\log p}{L}\nu_p(ip)
 G_{m(i)}\!\left(\frac pL,\log\frac{iL}{S}\right)
\end{equation}
when $p$ belongs to one of the selected bins. The identity
$\nu_p(ip)=\nu_p(i)+1$ makes the row sum exactly the discretized row
integral. Since
\[
 \log s_0<\log(iL/S)\le-\log b+w
\]
for all such sources once $n$ is large, \eqref{eq:row-error} and
\eqref{eq:strict-margins} make every regular row sum at least $1$.
Moreover,
\[
 \log(iL/S)+\log(p/L)=\log(ip/S),
\]
so \eqref{eq:support} puts every nonzero target strictly between
$be^wS$ and $ce^{-w}S$. These bounds place it in $(nq,T]$ for large $n$.

For the small sources $i\le I$, use primes $T/(2i)<p\le T/i$ with weights
\begin{equation}\label{eq:tiny-edge}
 \gamma\frac{2i}{T}\log p\,\nu_p(ip).
\end{equation}
The row sum is at least
\[
 \gamma\frac{2i}{T}
 \left(\vartheta(T/i)-\vartheta(T/(2i))\right),
\]
where $\vartheta(x)=\sum_{p\le x}\log p$. It tends uniformly to $\gamma$,
because $T/i\ge Tq/n\to\infty$ and
$\vartheta(X)-\vartheta(X/2)\sim X/2$. Thus each small row also has
weight at least $1$. Its targets lie in $(T/2,T]\subset(nq,T]$.

For a fixed target $j$, the incoming small-source weight is bounded by
\begin{equation}\label{eq:tiny-column}
 \gamma\frac{2I}{T}\sum_{p\mid j}\nu_p(j)\log p
 \le\gamma\frac{2I}{T}\log j
 \le\gamma\frac{2I}{T}\log T
 \longrightarrow\frac{2\gamma s_0}{c}.
\end{equation}
For regular sources, use \eqref{eq:regular-column} with the histogram of
$j$ and apply Lemma~\ref{lem:stability} to each actual incoming prime edge.
The combined small and regular column sum is at most
\[
 \gamma\left(\tau+\left(2Kh+C_0\frac{\log(VL)}{Lh}\right)B\right)
 +\gamma\frac{2I}{T}\log T<1
\]
for all sufficiently large $n$, by \eqref{eq:strict-margins}.
The large sources use the disjoint target interval $(n,nq]$.
Lemma~\ref{lem:fractional} completes the matching.

We have proved that every $c>\cstar$ admits a matching with right endpoint
$\lfloor cS\rfloor$ for all sufficiently large $n$. Therefore
\begin{equation}\label{eq:limsup}
 \limsup_{n\to\infty}\frac{f(n)}S\le\cstar.
\end{equation}
Combining \eqref{eq:liminf} and \eqref{eq:limsup} proves
Theorem~\ref{thm:main}.

\section{Formalization and verification}\label{sec:formalization}

Theorem~\ref{thm:main} is formalized in Lean~4 as the unconditional
declaration \texttt{Erdos710.erdos\_710}. Its statement uses the exact
open-interval minimum in \eqref{eq:original} and the limit along all
natural numbers. Both bounds have complete proofs, with no \texttt{sorry},
\texttt{admit}, or additional mathematical assumptions. The development
has passed a fresh kernel replay. Source revisions and reproducibility
details are recorded in Appendix~\ref{app:reproducibility}.

\appendix
\section{Reproducibility of the Lean formalization}\label{app:reproducibility}

The companion development is identified by commit
\begin{center}\small\ttfamily
7844854432654d58bfbf6f39c4fdac3da2d736ed.
\end{center}
It was rebuilt in isolation with Lean~4.35.0-rc3 and Mathlib~\cite{Mathlib}
at revision
\begin{center}\small\ttfamily
c55e6e786f49471c72fbddbec5415808896aec1e.
\end{center}
The prime number theorem is provided by the attributed source slice of
\cite{PNT}, at revision
\begin{center}\small\ttfamily
c39a751132c88b6e8080b74c74023fd95b3d8be0.
\end{center}

The finite matching definition indexes the divisors $1,\ldots,n$ by
\texttt{Fin n}, with divisor \texttt{i.val + 1}. The minimum is defined
using \texttt{Nat.find} and its existence follows from the quadratic
construction in Section~1. The development proves its equality with the
\texttt{sInf} definition in the Formal Conjectures project~\cite{FC}.
The final statement is
\begin{quote}\small\ttfamily
Erdos710.erdos\_710 : Erdos710.SourceAsymptoticFormula.
\end{quote}
It has no hypotheses and asserts the asymptotic equivalence of the
original minimum with $(\sqrt2/\exp(1))n\sqrt{\log n}$.

The recorded verification rebuilt 86 Lean source modules and passed 493
explicit theorem axiom audits. A fresh kernel replay checked every local
and imported declaration in the dependency closure of the final theorem
from an empty environment. Its only axioms are \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}, the standard Lean
foundations. The replay uses the kernel bundled with the pinned Lean
version. The repository documentation supplies the build instructions
and the correspondence between source modules and the proof above.

\end{document}